\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The sharp partial-theta threshold for collision-weighted permanents and path sums}}
\definecolor{ink}{HTML}{1A2D44}
\definecolor{sea}{HTML}{105F63}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\pair}[1]{\tbinom{#1}{2}}

\DeclareMathOperator{\per}{per}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\qt}{q_*}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[Collision weights and the partial theta function]{The sharp partial-theta threshold for collision-weighted permanents and path sums}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\begin{document}
\begin{abstract}
Give the terms using $k$ entries of a rank-one summand in a nonnegative permanent the additional weight $q^{\pair{k}}$. We prove that the set of rows using that summand is strongly Rayleigh for every matrix size precisely for $0\le q\le 0.3092493386\ldots$, the first spectral value of the partial theta function. The same threshold governs the number of paths using one edge of an acyclic network with fixed endpoints and free pairing. We determine the threshold at each finite size and give its convergent expansion in the reciprocal size.

For each fixed $0<q<1$ we construct $n+O_q(1)$ positive numbers whose $k$th elementary symmetric function is $q^{\pair{k}}/k!$ for every $k\le n$. This gives one permanent for the interacting path sum. A common interpolation parameter gives a second reduction with bounded error amplification uniformly up to $q=1$. We obtain a fully polynomial randomized approximation scheme under prescribed loads and a conditional sampler with total variation error $\delta$ in time polynomial in $\log(1/\delta)$, for arbitrary nonnegative row weights on acyclic networks and without degree or cut-rank bounds. This includes hierarchical gases with particle-dependent external fields and an infinite homogeneous hierarchy below the specified cells. The algorithm also works for general nonnegative multiplier sequences with efficiently computable entries.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.26\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.10\textwidth}@{}}
\toprule
\textbf{Question} & \textbf{Conclusion} & \textbf{Section}\\
\midrule
Which laws occur? & A factorial converts the entire class to products of linear factors. & \ref{sec:cut}\\
Where does stability end? & One double zero decides the transition at large size. & \ref{sec:finite}\\
How many positive weights suffice? & A real-rooted polynomial matches the first $n$ coefficients with bounded excess degree at fixed $q$. & \ref{sec:slots}\\
How is the sum evaluated? & A single permanent or a uniformly conditioned linear combination, with sampling under fixed loads. & \ref{sec:algorithm}\\
Hierarchical gases & Arbitrary particle weights and homogeneous infinite tails & \ref{sec:tails}\\
What if paths can cycle? & A positive coefficient formula for log-concave tables, including directed cycles. & \ref{sec:cycle}\\
\bottomrule
\end{tabularx}
\end{center}

\section{A rank-one choice in a permanent}\label{sec:start}
Let $B$ be a nonnegative $n$ by $n$ matrix and $u,v$ nonnegative vectors. Using either $B_{ij}$ or $u_i v_j$ at each row of a permutation gives the polynomial
\begin{equation}\label{eq:base}
 \per(B+\operatorname{diag}(z)uv^\top)
   =\sum_{S\subseteq[n]} R_S z^S,\qquad z^S=\prod_{i\in S}z_i .
\end{equation}
Rows in $S$ make the common choice. Charge one collision for every pair of such rows. For $0\le q\le1$ the resulting polynomial is
\[
 P_q(z)=\sum_S q^{\pair{|S|}}R_S z^S .
\]
We take $0^0=1$ and discuss laws only when the total mass is positive. A polynomial is real stable if its coefficients are real and it is nonvanishing whenever all variables lie in the open upper half-plane. A random subset with real stable generating polynomial is strongly Rayleigh. In particular it is negatively associated \cite[Theorem 4.9]{BBL}, and its size has the law of a sum of independent Bernoulli variables, by factoring its diagonal specialization.

Write $\fall nk=n!/(n-k)!$ and put
\begin{equation}\label{eq:two}
 J_{n,q}(z)=\sum_{k=0}^n\fall nk q^{\pair k}z^k,\qquad
 \Theta_q(z)=\sum_{k\ge0}q^{\pair k}z^k\quad(0<q<1).
\end{equation}
Our convention is $\Theta_q(z)=\theta(q,z/q)$ in the notation of Kostov \cite{Kostov}.

\begin{thm}\label{th:main}
For each $n\ge2$, the following conditions on $q\in[0,1]$ are equivalent.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item The set $S$ is strongly Rayleigh for every $B,u,v$ in \eqref{eq:base}.
\item Its size is a sum of independent Bernoulli variables in law for every such choice.
\item $J_{n,q}$ has only real zeros.
\end{enumerate}
The admissible interval is $[0,q_n]$. Its upper endpoints decrease strictly from $q_2=1/2$ to the first spectral value $\qt=0.3092493386\ldots$ of the partial theta function. The identity matrix with $u=v=\mathbf1$ witnesses failure at every $q>q_n$.
\end{thm}

\begin{thm}\label{th:asym}
There is a real analytic function $Q$ near $0$ such that $q_n=Q(1/n)$ for every sufficiently large $n$. If $\xi$ is the double zero of $\Theta_{\qt}$, then
\begin{equation}\label{eq:exp}
 \frac{q_n}{\qt}=1+\frac1n+
 \left(1+\frac{\xi\Theta_{\qt}'''(\xi)}{3\Theta_{\qt}''(\xi)}\right)\frac1{n^2}
 +O(n^{-3}).
\end{equation}
The coefficient of $n^{-2}$ is approximately $0.61134466$.
\end{thm}

The restriction on the marked summand is sharp. With $B=I_2$ and the marked matrix equal to the transposition matrix, the size polynomial is $1+qz^2$. For every $q>0$ it has nonreal zeros, a property preserved by sufficiently small strictly positive perturbations. The background $B$ in Theorem~\ref{th:main} can have arbitrary rank.

\smallskip

\subsection{Why these two series occur}
The common choice forgets which of $k$ incoming rows uses which of $k$ outgoing columns. Restoring the pairing multiplies the count by $k!$. This factor converts a question about the deformed exponential $\sum q^{\pair k}z^k/k!$ to one about $\Theta_q$. In the opposite direction, realizing $k$ uses by distinct choices among finitely many copies introduces the same factorial. Thus the deformed exponential governs the construction of the finite lists.

The original counting question was to retain a collision weight while eliminating intermediate assignment sums. We use two ideas suggested by Zhang \cite[\S\S1.2 and 9.4]{Zhang}. We keep a selected level visible during a change of representation, and later remove all the finite-size factors with one interpolation. The factorial identity, the network formulation and the two zero problems below are independent of the arithmetic setting of that paper.

\section{Opening one edge}\label{sec:cut}
Consider a finite directed acyclic graph with $n$ labelled starts and $n$ terminal places. Each start chooses one directed path to a terminal. Each terminal must be used once. We sum over all pairings between starts and terminals. Starts and terminals may be separated into distinct vertices using trivial edges. Each edge $e$ has activity $a_e\ge0$ and weight $q_e^{\pair{k_e}}$ when $k_e$ paths use it. Activities multiply along paths. A load $k_e$ can instead be fixed to a prescribed integer, with a constant multiplier for that load. Parallel edges are distinguished.

For example, let each row choose a leaf with weights $A_{ic}$. From the leaf follow its unique path up a rooted tree to the root. Connect the root to $n$ terminal places by unit edges. Each assignment occurs $n!$ times. Write $k_v$ for the number of chosen leaves below $v$, including
$v$ itself if it is a leaf. Giving the edge from $v$ to its parent
the parameter $q_v$ therefore gives the path sum
\[
 n!\sum_{c_1,\ldots,c_n}\prod_{i=1}^n A_{i c_i}
                     \prod_{v\ne\mathrm{root}}q_v^{\pair{k_v}}.
\]
A prescribed cell count fixes the load on its outgoing edge.
This realizes arbitrary one-body weights without a rank restriction.

\begin{lem}\label{lem:mult}
The operation multiplying the coefficient of the $k$th power of one variable by $r^{\pair k}$, $0\le r\le1$, preserves stability or gives zero. For $0<r<1$ it takes a polynomial with all roots negative to one with simple negative roots, provided its degree is positive.
\end{lem}
\begin{proof}
For clarity, apply the univariate operation to a product of factors $1+cz$ with $c>0$. Adding a factor replaces the transformed polynomial $p(z)$ by $p(z)+czp(rz)$. If the positive zeros $t_i$ of $p(-t)$ satisfy $t_i/r<t_{i+1}$, the new polynomial has sign $(-1)^i$ at both $t_i$ and $t_i/r$. There is one new root before $t_1$, one between $t_i/r$ and $t_{i+1}$ for each $i$, and one beyond the last $t_i/r$. This proves the separation inductively, starting at degree one.

For any sequence $\gamma_k$, if $\sum_{k=0}^m\binom mk\gamma_k z^k$ has only nonpositive roots and nonnegative coefficients, its diagonal action on one variable of degree at most $m$ preserves stability or gives zero. Indeed, for positive constant term, factor out that constant, write the remaining polynomial as $\prod_{i=1}^m(1+c_i z)$ and polarize the chosen variable to $m$ variables. The substitution $z_i=c_i z$ gives the assertion by Grace--Walsh--Szeg\H{o} \cite{BB}. Zero coefficients at the ends follow by limits. Apply this to the transform of $(1+z)^m$. The endpoints $r=0,1$ follow by continuity.
\end{proof}

In topological order, propagate the generating polynomial of path tips. A tip variable is replaced by the sum of the activity-weighted outgoing edge variables. On each edge apply Lemma~\ref{lem:mult} before merging its tips at the next vertex. A fixed load is enforced by coefficient extraction and reinsertion of its monomial, which preserves stability by differentiation and specialization. Finally extract degree one at every terminal. These operations also work in the presence of auxiliary variables.

\begin{thm}\label{th:cut}
Remove the penalty at one edge, retaining its activity. Let $R_k$ be the total resulting weight at load $k$. Then
\begin{equation}\label{eq:g}
 G(z)=\sum_{k=0}^n R_k z^k/k!
\end{equation}
has only real nonpositive roots whenever it is nonzero. Conversely every such polynomial of degree at most $n$ with nonnegative coefficients occurs. Consequently, with any nonnegative table $w(k)$ at the selected edge, the possible probability polynomials are precisely the normalizations of
\[
 \sum_{k=0}^n k!\,w(k)\,[x^k]\prod_{i=1}^n(d_i+c_i x)\ z^k,\qquad d_i,c_i\ge0.
\]
\end{thm}
\begin{proof}
Cut the edge $u\to v$. Paths entering it now terminate in a variable $x$ after paying the activity. At $v$ add $N\ge n$ new labelled starts. Each can either stay unused, marked by $y$, or continue from $v$. Impose the same terminal conditions as before. The resulting stable polynomial is
\begin{equation}\label{eq:cut}
 \sum_k\binom Nk R_k x^k y^{N-k}.
\end{equation}
In fact $k$ terminated paths require exactly $k$ new starts. For any fixed set of these starts, pair them in increasing order with the terminated paths ordered by their original labels. This gives a bijection preserving every uncut load. The order convention accounts for the absence of an extra $k!$ in \eqref{eq:cut}. Put $x=z/N$, $y=1$ and pass to the limit by Hurwitz's theorem.

For the converse, start $i$ has a private route to terminal $i$ of weight $d_i$ or a route of weight $c_i$ to the common edge. From that edge every terminal is accessible at unit weight. For a chosen set of $k$ users the $k$ vacated terminals can be filled in $k!$ ways. This realizes the stated product and hence every $G$ by factorization.
\end{proof}

\begin{cor}\label{cor:log}
With the penalty restored, the probabilities $p_k$ have interval support and satisfy
\[
 p_{k-1}p_{k+1}\le q_e\,\frac{d-k}{d-k+1}\,p_k^2\qquad (1\le k<d),
\]
where $d=\deg G$. For $q_e=e^{-\lambda}$ and $\lambda\ge1$ the variance exceeds the minimum for an integer variable of that mean by at most $C e^{-\lambda/2}$, uniformly in the rest of the network.
\end{cor}
\begin{proof}
Apply Newton's inequalities to $G$, using $k!\binom dk=\fall dk$. If $m$ is a mode, then $p_{m\pm j}\le p_m e^{-\lambda\pair j}$ and the smaller neighbor has mass at most $p_m e^{-\lambda/2}$. Moving everything except the mode and its larger neighbor to the mode changes the first two moments about $m$ by $O(e^{-\lambda/2})$. The minimum variance at mean $x$ is $\{x\}(1-\{x\})$, attained by two adjacent integers, and this function is 1-Lipschitz.
\end{proof}

\subsection{A subset of rows}
Suppose each start has a choice between an arbitrary private entry into the network and an entry of weight $u_i$ into the same vertex through a common edge. The private routes may share subsequent edges. Mark common users separately. In the cut construction, a common user stops immediately and contributes $u_i z_i$. The proof of \eqref{eq:cut}, followed by rescaling all $z_i$ by $1/N$ and division by $y^{N-n}$, now gives the stable homogeneous polynomial
\begin{equation}\label{eq:hom}
 \sum_S \frac{R_S}{|S|!}z^S y^{n-|S|}.
\end{equation}
Here $R_S$ excludes the common penalty. A direct instance is \eqref{eq:base}, with private weights $B_{ij}$ and exit weights $v_j$.

For an arbitrary common table $w(k)$, suppose $\sum_{k=0}^n\fall nk w(k)z^k$ has only real nonpositive zeros. Multiplication of the coefficient of $y^{n-k}$ by $k!w(k)$ preserves stability by the reversed polynomial test in Lemma~\ref{lem:mult}. Set $y=1$. For an internal edge use the same argument with the homogenization of \eqref{eq:g}, obtained already from \eqref{eq:cut}. Necessity in both cases follows from the private routes with $d_i=c_i=1$. With $w(k)=q^{\pair k}$ this proves the equivalences in Theorem~\ref{th:main} and the identical threshold for any single internal load. The subset statement uses a common entry choice. Tracking the identities of paths through an arbitrary interior edge is a different observable.

\section{The finite thresholds}\label{sec:finite}
The admissible parameters form a closed interval by Lemma~\ref{lem:mult} and closure. The interval begins at zero. The relation
\[
 J_{n-1,q}(z)=J_{n,q}(z)-\frac zn J_{n,q}'(z)
\]
is differentiation of the reversed polynomial followed by reversal and division by $n$. Hence $q_{n-1}\ge q_n$. The quadratic gives $q_2=1/2$.

For fixed $0<q<1$, the polynomials $J_{n,q}(z/n)$ converge locally uniformly to $\Theta_q(z)$. Conversely if $\Theta_q$ is a locally uniform limit of polynomials with nonnegative coefficients and only nonpositive roots, then $J_{n,q}$ is real-rooted for every $n$. Indeed, for such a polynomial $p$, the polynomial $p(\partial_x)x^n$ is real-rooted by Rolle's theorem applied to the factors $\partial_x+c$, $c\ge0$. Reverse to degree $n$ and take the limit. Kostov's description \cite[pp.~1--2]{Kostov} places $\Theta_q$ in this class precisely for $q\le\qt$. At $\qt$ its rightmost zero $\xi$ is double and the others are simple. This proves the value of the limit.

\subsection{Keeping track of all the other zeros}
A local analysis at a double zero would give only a candidate transition if another pair could leave the real axis first. The following sign estimate controls every remaining zero. Write
\[
 F(h,q,z)=\sum_{k\ge0}\left(\prod_{i=0}^{k-1}(1-ih)\right)q^{\pair k}z^k .
\]
It is analytic for $|q|<1$ and arbitrary finite $h,z$, by normal convergence. At $h=1/n$ it is $J_{n,q}(z/n)$. Put
\[
 r_k=\frac{n}{n-k+1}q^{-k+1/2},\qquad 1\le k\le n .
\]

\begin{lem}\label{lem:sign}
For $0<q\le1/3$ and $2\le k\le n$ the sign of $F(1/n,q,-r_k)$ is $(-1)^k$.
\end{lem}
\begin{proof}
Divide by the signed $k$th term and set $m=n-k$. On the two sides of that term the relative absolute values at distance $j$ are
\[
 q^{j^2/2}\frac{\fall mj}{(m+1)^j},\qquad
 q^{j^2/2}\frac{(m+1)^j}{(m+1)(m+2)\cdots(m+j)} .
\]
Use zero outside the range. The two alternating tails decrease. Retaining the first two distances and bounding the third gives a lower bound
\[
 1-\sqrt q\left(1+\frac m{m+1}\right)
 +q^2\left(\frac{m+1}{m+2}+\frac{m(m-1)}{(m+1)^2}\right)-2q^{9/2}.
\]
This is at least $1-2\sqrt q+2q^2-2q^{9/2}$ since $\sqrt q\ge4q^2$. The last expression decreases up to $1/3$, where it exceeds $0.05$.
\end{proof}

For sufficiently small $q$ the same alternating estimate at $k=1$ gives a negative value. Thus exactly two zeros, counted with multiplicity, have absolute value below $r_2$ and exactly one lies in each successive interval $(r_k,r_{k+1})$ on the negative ray, $2\le k<n$. These counts persist for $0<q\le\min(q_n,1/3)$ by continuity and Lemma~\ref{lem:sign}. When $q_n<1/3$, at least one multiple zero must occur at $q_n$ since simplicity would persist. Hence the first two zeros meet in a double zero and every other zero is simple. The reversed derivative then has only simple zeros by Rolle's theorem, so $q_{n-1}>q_n$.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{threshold.pdf}
\caption{At $q=\qt$ the first two zeros meet at $r=-\xi$. For $n$ finite the transition lies above $\qt$. The right panel uses integer tests through $n=16$ and numerical solutions of $F=F_z=0$ afterwards. The straight segments only join the displayed values.}
\label{fig:threshold}
\end{figure}

For the small sizes the following rational brackets finish strict monotonicity. Each integer $a$ in the table gives $a<10^6 q_n\le a+1$.
\[
\begin{array}{c|rrrrrrr}
 n&2&3&4&5&6&7&8\\\hline
 a&499999&430368&397262&378144&365766&357122&350755\\[2pt]
 n&9&10&11&12&13&14&15\\\hline
 a&345874&342015&338889&336306&334136&332287&330693
\end{array}
\]
Here is a reproducible integer test for the table. For $q=u/v$ form the polynomial with coefficients $\fall nk u^{\pair k}v^{\pair n-\pair k}$. Begin with this polynomial $A$ and $B=A'$. While $B$ has positive degree, replace the pair by $B,-\operatorname{rem}(A,B)$, clearing denominators by positive factors. Accept if and only if the degrees drop by one each time and all leading coefficients are positive. This is Sturm's theorem at the two infinities, since the maximal variation difference requires the full chain and precisely these signs. The lower endpoint passes and the upper fails in each column. Strict simplicity below the threshold follows by applying Lemma~\ref{lem:mult} at a smaller parameter ratio. The accompanying \texttt{channel\_threshold.py} checks both endpoints for $2\le n\le16$. This proves Theorem~\ref{th:main}.

\begin{proof}[Proof of Theorem~\ref{th:asym}]
Let $z_n$ be the double zero of $F(1/n,q_n,z)$ for $n\ge14$. By the interval bound $|z_n|\le r_2=O(1)$. Every limit point must be a multiple zero of $\Theta_{\qt}$, so $z_n\to\xi$. At $(0,\qt,\xi)$ one has
\[
 qF_q=z^2F_{zz}/2\ne0.
\]
The equations $F=F_z=0$ have nonsingular Jacobian in $(q,z)$. Their analytic solution therefore gives $Q(h)$ and the location of the double zero for $h$ near zero. This proves convergence of the expansion.

At $h=0$, $F_h=-qF_q$ as functions of $q,z$. Differentiating both equations gives $Q'(0)=\qt$ and zero first derivative for the root. Write $Q(h)=\qt\exp(h+c h^2+O(h^3))$. In the $k$th coefficient the linear terms cancel. The multiplier of $h^2$ relative to the constant coefficient in $h$ is
\[
 c\pair k-\frac12\sum_{i=0}^{k-1} i^2
 =\left(c-\tfrac12\right)\pair k-\frac{\fall k3}{6}.
\]
The change of the root makes no contribution at this order since $F_z=0$. Summing at $\xi$ gives $c=1/2+\xi\Theta_{\qt}'''(\xi)/(3\Theta_{\qt}''(\xi))$, proving \eqref{eq:exp}.
\end{proof}

\section{Positive representations of collision weights}\label{sec:slots}
We now require a finite list of positive numbers $u_1,\ldots,u_N$ such that
\begin{equation}\label{eq:slot}
 k! e_k(u_1,\ldots,u_N)=q^{\pair k}\quad(0\le k\le n),
\end{equation}
where $e_k$ is elementary symmetric. The left side is the weight of all injections of $k$ distinct objects into $N$ places. Merely truncating the deformed exponential can produce nonreal roots. We will allow a bounded number of extra terms while keeping the desired coefficients unchanged.

\begin{thm}\label{th:complete}
Suppose $n\ge2$, $0<q<1$ and $D=(1-q)^{-1}$. The minimum length $N_{\min}$ in \eqref{eq:slot} satisfies
\begin{equation}\label{eq:bound}
 \max(n,\lceil D\rceil)\le N_{\min}\le n+\lceil10D^2\rceil .
\end{equation}
For rational $q$ one can construct a rational polynomial with simple negative zeros whose reciprocal root magnitudes give such a list, in bit time polynomial in $n,D$ and the input bit length. In particular the excess over the degree is bounded uniformly in $n$ for each fixed $q$.
\end{thm}
\begin{proof}
The coefficient of order $n$ requires $N\ge n$. The first two give $\sum u_i=1$ and $\sum u_i^2=1-q$. Cauchy--Schwarz gives the other lower bound.

Write $f(z)=\sum_{k\ge0} q^{\pair k}z^k/k!$. We need only elementary facts about its zeros, for which more precise asymptotics are known \cite{WZ}. In the factorization
\begin{equation}\label{eq:inf}
 f(z)=\prod_{i\ge1}(1+b_i z),\quad \sum b_i=1,\quad 0<b_{i+1}\le q b_i ,
\end{equation}
the separation follows directly from Lemma~\ref{lem:mult}. Indeed the transformed polynomials $(1+z/m)^m$ have factorizations with coefficients summing to one and decreasing geometrically with ratio at most $q$. Pass to a coordinatewise convergent subsequence. The uniform tail bound yields \eqref{eq:inf}, and infinitude follows from the nonzero coefficients. Comparing $e_i$ with $e_{i-1}\sum_{j\ge i} b_j$ gives
\begin{equation}\label{eq:bi}
 b_i\ge (1-q) q^{i-1}/i.
\end{equation}

Set $A(z)=\prod_{i\le n}(1+b_i z)$ and $t_i=q^{-1/2}/b_i$. The sign of $A(-t_i)$ is $(-1)^i$. On either side of the gap containing $t_i$ the factor ratios are bounded by the geometric separation. Thus
\[
 \frac{|A(-t_i)|}{A(t_i)}
 \ \ge\ C_q=\prod_{\ell\ge0}
 \left(\frac{1-q^{\ell+1/2}}{1+q^{\ell+1/2}}\right)^2
 \ \ge\ e^{-5D}.
\]
Indeed, writing $\beta=-\log q$,
\[
 -\log C_q=4\sum_{j\ge1,\ j\ {\rm odd}}\frac{q^{j/2}}{j(1-q^j)}
 \le\frac4\beta\sum_{j\ge1,\ j\ {\rm odd}}j^{-2}
 =\frac{\pi^2}{2\beta}<5D .
\]

Leave a gap of $s=\lceil10D^2\rceil$ factors after $A$. Approximate their weights $b_{n+j}$ by positive rationals $\tilde b_{n+j}$ with relative errors at most
$\delta=2^{-20\lceil D\rceil}/(16\lceil D\rceil^2)$. Put
\[
 B(z)=\prod_{j=1}^s(1+\tilde b_{n+j}z),\qquad
 H(z)=\frac{f(z)}{A(z)B(z)},\qquad
 R(z)=[f(z)/B(z)]_{\le n},
\]
where brackets truncate at the indicated degree. For $\|p\|_t=\sum_j|p_j|t^j$ the geometric tail gives
\[
 \sum_{i>n+s} b_i t_n\le D q^{s+1/2}\le D e^{-10D}.
\]
For $i=n+1,\ldots,n+s$ we have $\tilde b_i t_n\le(1+\delta)\sqrt q\le1-1/(4D)$. Each replacement factor $(1+b_i z)/(1+\tilde b_i z)$ differs from one in norm at $t_n$ by at most $4D\delta b_i t_n$. Submultiplicativity therefore gives
\[
 \|H-1\|_{t_n}\le \exp(D e^{-10D}+4D^2\delta)-1<e^{-5D}.
\]
It follows that $|R(-t_i)-A(-t_i)|<e^{-5D} A(t_i)$ for all $i\le n$, since $R-A=[A(H-1)]_{\le n}$. The $n$ sign changes give all the roots of $R$, and those of $B$ lie further left. The middle weights can be chosen distinct by separation. The product $RB$ is the required completion.

\smallskip
\noindent\emph{Finding the rational middle weights.}
For $i\le n+s$ consider the two radii $(1\pm\delta/4)/b_i$. On either circle $|f(z)|$ is least at the negative real point. The $i$th factor has modulus $\delta/4$ there. The other factors have ratios to their positive-axis values at least those in the product defining $C_q$, since $1-\delta/4\ge\sqrt q$ and $1+\delta/4\le q^{-1/2}$. Hence $|f(z)|\ge\delta e^{-5D}/4$ on these circles.

By \eqref{eq:bi} all radii are below $T=2(n+s)Dq^{-(n+s)}$. Truncate the rational Taylor series of $f$ with absolute error less than $\delta^2/100$ up to $T$. A polynomially bounded degree suffices, since
$q^{\pair k}T^k\le 2^{-k}$ once $(k-1)/(2D)\ge\log(2T)$, and a further $O(\log(1/\delta))$ terms suffice. All coefficient bit lengths are polynomial. Rouch\'e's theorem puts one root in each of the indicated annuli, in order from the origin, and none in the intervening gaps. That root is real by conjugation and negative by positivity. Rational real-root isolation \cite{BPR} and refinement of its reciprocal to a further relative error $\delta/4$ give the claimed inputs for $B$. Formal division through degree $n$ has polynomial bit cost by a common denominator raised to at most the $n$th power. This completes the construction.
\end{proof}

In practice one can try a shorter middle block and certify it by signs. At $n=36$ the file \texttt{positive-completions.json} gives lengths $40,61,200$ for $q=1/2,3/4,9/10$ respectively. These are upper bounds. For each list of rational middle weights
the script divides the Taylor polynomial by the corresponding factors
through degree $36$. The $36$ rational probes certify alternating
signs, and multiplication recovers all prescribed coefficients. At $q=0$ a single place suffices. At $q=1$ no finite list can satisfy the first two equations for positive $k$, and an unpenalized edge can be left unchanged.

\section{From all the interactions to ordinary permanents}\label{sec:algorithm}

\subsection{A single permanent for fixed repulsion}
At every interacting edge $e$ install a list of $N_e$ places. A traversal must take a place from its list, of weight $u_{ei}$, and a place can be used only once. Give a prescribed load $h_e$ exactly $h_e$ places and require all of them to be used. An edge prescribed to carry zero is removed. Keep neutral edges, those with $q_e=1$ and free load, without places.

\begin{prop}\label{prop:matching}
For the acyclic network of Section~\ref{sec:cut}, lists satisfying \eqref{eq:slot} give one permanent of order $n+\sum_e N_e$ for its partition function, up to explicit constants. The identity is valid with signed activities. For nonnegative activities the matrix is nonnegative. At fixed $0<q<1$ each free edge with this parameter requires at most $n+\lceil10/(1-q)^2\rceil$ places.
\end{prop}
\begin{proof}
Form a bipartite matrix with rows the starts and all places, and columns the terminals and all places. A place as a row stands at the head of its edge, and as a column at the tail. Enter the sum of activity products over all neutral paths from a row location to a column location, including the empty path at a coincident location. For a place column multiply this sum by the edge activity and the weight of the place. Add one on the diagonal of each optional place to indicate nonuse. The path sums are computed in topological order.

Expand a permutation and its chosen neutral paths. After unused places are removed, every component runs from a start to a terminal, since a cycle of used places would give a directed cycle in the network. Thus each routing contributes once per injection of its labelled traversals into the lists. The total factor at $e$ is $k_e!e_{k_e}(u_e)$. For a prescribed load use unit place weights, divide by $h_e!$ and restore its prescribed constant. The asserted order and signs follow immediately.
\end{proof}

The matrix entries from Theorem~\ref{th:complete} can be algebraic. Each place weight is represented separately by a rational polynomial and an isolating interval. No arithmetic in a common splitting field is required for approximation. In particular, fixed repulsion permits a linear number of places per edge even when the desired relative error is arbitrarily small.

\subsection{One interpolation for the whole network}
When $q$ is close to one, $1/(1-q)$ can be exponential in the input length. Instead use $N\ge n$ places at each free penalized edge with weights given by
\[
 \sum_{k=0}^N \binom Nk q_e^{\pair k}(z/N)^k
     =\prod_{i=1}^N(1+u_{ei}z).
\]
They are nonnegative by Lemma~\ref{lem:mult}, allowing zero weights. Its effect at load $k$ is the target value times $\prod_{i=1}^{k-1}(1-i/N)$. Write $W(\pi)$ for the desired weight of a routing $\pi$, and $E'$ for the set of edges where we use this construction.
\begin{thm}\label{th:inter}
Let $d$ be any upper bound on $\sum_{e\in E'}(k_e-1)_+$ for a routing. One can take $d=(n-1)|E'|$. There are $d+1$ integers $N_j\ge n$ of polynomial size and explicit rational numbers $\alpha_j$ with $\sum_j|\alpha_j|<3/2$ such that
\[
 \sum_\pi W(\pi)=\sum_{j=0}^{d}\alpha_j Z_{N_j},
\]
where $Z_N$ is the permanent of Proposition~\ref{prop:matching} with the lists above and the prescribed constants included. For positive weights a relative error $\epsilon$ in every $Z_{N_j}$ contributes at most $3\epsilon/2$ times the desired sum. For signed weights the bound is $3\epsilon/2$ times the sum of absolute routing weights if the errors at the nodes are bounded relative to those absolute masses.
\end{thm}
\begin{proof}
The entire deformation is a polynomial of degree at most $d$ in one scalar,
\begin{equation}\label{eq:deform}
 Z(t)=\sum_\pi W(\pi)\prod_{e\in E'}\prod_{i=1}^{k_e-1}(1-it),
 \qquad Z(1/N)=Z_N .
\end{equation}
Every factor at the nodes lies in $[0,1]$. It remains to control the norm of evaluation at zero. For $d=0$ use $N=n$. Otherwise put
\[
 R=64(n+d)d^3,\qquad N_0=64R,\qquad
 N_j=\lceil R/j^2\rceil\quad(1\le j\le d).
\]
For the scaled abscissas $x_j=R/N_j$ the Lagrange coefficients are
$\alpha_j=\prod_{\ell\ne j}x_\ell/(x_\ell-x_j)$. We have $x_0=1/64$ and $0\le j^2-x_j\le d^4/R\le1/64$.

First omit $x_0$. At the unperturbed nodes $j^2$ the absolute coefficients are
\[
 \prod_{1\le\ell\le d,\ \ell\ne j}\frac{\ell^2}{|\ell^2-j^2|}
 =\frac{2(d!)^2}{(d-j)!(d+j)!}\le2.
\]
Perturbation decreases the numerators and multiplies the reciprocal denominators together by at most
$\exp(\sum_{\ell\ne j}1/(32|\ell^2-j^2|))\le e^{\pi^2/96}$,
using $|\ell^2-j^2|\ge|\ell-j|^2$. Hence each coefficient has magnitude below three. Restoring $x_0$ multiplies it by at most $1/(62j^2)$. Finally
\[
 |\alpha_0|=\prod_{\ell=1}^d\left(1+\frac{x_0}{x_\ell-x_0}\right)
 \le\exp(\pi^2/372).
\]
These bounds give the claimed norm and the error statements.
\end{proof}

The coefficients depend only on $n,d$. They work unchanged when an additional statistic is marked in $W$. In particular the identity holds separately on every event. This statement is algebraic. An algorithm for a restricted event also needs a way to compute the corresponding node values. Prescribed edge counts have that property.

\subsection{Relative approximation and conditional sampling}
\begin{thm}\label{th:fpras}
For rational nonnegative activities and $q_e\in[0,1]\cap\mathbb Q$ on an acyclic network, the partition function has a fully polynomial randomized approximation scheme. The same holds with any consistent list of prescribed loads. Zero mass is decidable in polynomial time. For positive mass the law can be sampled within total variation distance $\delta$ in bit time polynomial in the input size and $\log(1/\delta)$. No bound on degree or on a cut rank is required.
\end{thm}
\begin{proof}
Remove edges of zero activity, and give an edge with $q_e=0$ capacity one. Prescribed loads give matching lower and upper capacities. Checking feasibility of the resulting integral flow with unit starts and terminals decides positivity by path decomposition. Infeasible prescribed constants are handled first.

For the approximation assertion, apply the permanent algorithm of Jerrum, Sinclair and Vigoda \cite{JSV} to Theorem~\ref{th:inter} with simultaneous error control. The rational Jensen polynomials have polynomial degree and coefficient bit length. Their nonzero reciprocal root magnitudes have polynomial bit length bounds above and below on the logarithmic scale by the ordinary root bounds in both directions. Approximate each to relative error at most $\epsilon/(100L)$ where $L=\max(1,n|E'|)$, leaving zero weights zero. Each term uses at most $L$ of them, so every positive term changes by a factor in $[e^{-\epsilon/50},e^{\epsilon/50}]$. The neutral sums have polynomial bit length, using a product of the edge denominators and the exponential bound on the number of paths. Rational entry weights reduce to the zero-one permanent as detailed below. Relative error $\epsilon/10$ in each rational permanent with failure probability at most $1/(4(d+1))$ suffices by the norm estimate, for $0<\epsilon\le1$. Clip a negative estimate to zero.

For sampling we can use a single value $N=\max(n,4Ln)$, independent of $\delta$. The products in \eqref{eq:deform} lie between $3/4$ and $1$, since the sum of their deficits is at most $Ln/N$. Approximate the place weights to relative error $1/(100L)$. For each routing $\pi$ its new weight $\widetilde W(\pi)$ satisfies
\[
 \tfrac12 W(\pi)\le\widetilde W(\pi)\le 2W(\pi).
\]
The ratio is computable exactly from the loads by elementary symmetric polynomials of the rounded rational lists. A perfect matching chosen proportionally to its weight, with the neutral paths filled in by their conditional path probabilities, projects to the proposal proportional to $\widetilde W$. Accept it with probability $W/(2\widetilde W)$. With ideal proposals this gives the desired distribution and acceptance probability at least $1/4$.

For completeness, clear denominators rowwise to get integer weights. Replace an entry of positive integer weight $a$ by a private directed acyclic graph with $a$ paths from its row to its column, using $O(1+\log a)$ vertices. Reading the digits from the leading one, make two disjoint two-edge extensions of the previous terminal to a new terminal, and add a direct path from the source for a digit one. Use fresh internal vertices even for a single path. Split each internal vertex into a row and column with the unused diagonal edge as in Proposition~\ref{prop:matching}. The resulting zero-one perfect matchings give precisely the required multiplicities. This also allows use of the almost uniform sampler of \cite[\S2.1 and \S3]{JSV} in time polynomial in the graph size and the logarithm of inverse error.

Take $T=\lceil\log(2/\delta)/\log(4/3)\rceil$ trials, with a fixed feasible fallback. Use total variation error at most $\delta/(2T)$ per trial, including the path choices and the acceptance coin. Rational choices can be rounded to this budget by using a polynomial number of fair bits. Coupling gives error at most $\delta/2$ from these approximations and at most $\delta/2$ from exhausting the trials. Since prescribed loads were imposed in the matrix, their original probability does not enter the bound.
\end{proof}

For fixed $r$, pinning all $(n+1)^r$ possible loads on $r$ specified edges and dividing by the unrestricted mass gives simultaneous relative estimates for the whole joint law, including exponentially small positive probabilities. Amplify before taking a union bound.

In the row model this gives relative estimates for any laminar family of sets and arbitrary nonnegative $A$. Zero leaf collisions on a square matrix give the permanent itself. An efficient exact evaluation of all node permanents remains an additional requirement for unrestricted exact counting.
\subsection{Multiplier sequences and hierarchical gases}\label{sec:tails}

\begin{thm}\label{th:multapprox}
In Theorems~\ref{th:inter} and~\ref{th:fpras} the free collision factors can be replaced independently by tables $w_e(k)$ with $w_e(0)=1$ whose Jensen polynomials
\[
 J_{e,N}(z)=\sum_{k=0}^N\binom Nk w_e(k)z^k
\]
have only nonpositive real zeros and nonnegative coefficients. For bit complexity assume the entries through $N$ are rational and computable in time polynomial in $N$ and the input size. It suffices to have the zero condition for the degrees used in the constructions.
\end{thm}
\begin{proof}
Factor $J_{e,N}(z/N)$ into $1+u_i z$, padding with zero weights. Then
$k! e_k(u)=w_e(k)\prod_{i=1}^{k-1}(1-i/N)$ for $1\le k\le n$. This is exactly the common deformation~\eqref{eq:deform}. Support is an initial interval, so feasibility uses its upper capacity. Isolate the distinct roots of the square-free factors with their multiplicities. The preceding rounding, interpolation and acceptance arguments apply without change.
\end{proof}

\begin{cor}\label{cor:gas}
Let each of $n$ labelled particles choose a leaf $c$ of a finite rooted tree with its own nonnegative rational weights $A_{ic}$. Give every subtree an independent rational collision parameter in $[0,1]$ and allow prescribed occupancies. There is an FPRAS and a sampler with the guarantees of Theorem~\ref{th:fpras}, without rank or degree conditions. They also apply if below each leaf particles continue by independent uniform choices among $b\ge2$ children at each step, with an infinite sequence of level-dependent repulsions $q_j^{\pair k}$ identical across cells at each level. Here $b$ is fixed, $0<q_j\le1$ is rational and its numerator and denominator can be computed in polynomial time in $j$ and the description length. Samples of the infinite paths use lazy independent digits after a finite prefix.
\end{cor}
\begin{proof}
For the finite tree use the network in Section~\ref{sec:cut} and divide by $n!$. For the infinite extension first stop after $H$ further levels. Let $w(k)$ be the partition function for $k$ uniform particles in the remaining subtree. It is a multiplier sequence in the sense of Theorem~\ref{th:multapprox}. At the bottom $w(k)=1$. If the exponential generating function below a child is $G(z)$, multiply its $k$th coefficient by $q_j^{\pair k}$ and denote the result by $G_q(z)$. The parent's function is $G_q(z/b)^b$ by the multinomial formula. Starting with $e^z=\lim_m(1+z/m)^m$, Lemma~\ref{lem:mult} and products give locally uniform limits of polynomials with nonpositive real zeros. Convergence after a multiplier follows by coefficient domination on positive real disks. For a polynomial $P$ with these zeros, $P(\partial_x)x^N$ has only nonpositive zeros by factoring $P$ and applying Rolle's theorem to each first-order factor. Reversal gives $\sum_k\binom Nk P^{(k)}(0) z^k$. Passage to the limit proves the asserted Jensen property. Recursion through degree $N$ takes polynomial bit time. At level $j$ a common denominator for a coefficient of the normalized mass through $N$ uses at most $b^N$ and $\operatorname{den}(q_j)^{\pair N}$, since there are at most $N$ moves and $\pair N$ collisions in that level across all cells. Multiply these bounds over levels.

A relative truncation estimate avoids any lower bound on the mass of the conditioning event. Conditional on the choices of the original leaves, the stopped law inside each leaf has stable occupations by the identical-row argument. Explicitly propagate a power of a common tip variable down the tree by uniform substitution and Lemma~\ref{lem:mult}. Each depth-$H$ count for $k$ particles therefore has a Bernoulli sum law of mean $k/b^H$. Its expected number of pairs is at most half the squared mean. The probability of any unresolved pair is at most $\eta=n^2/(2b^H)$ after summing over cells and leaves. On the complementary event all later factors equal one. The infinite mass is between $1-\eta$ and one times the stopped mass, and the stopped path law continued by uniform digits has total variation distance at most $\eta$ from the infinite law, by rejection with the remaining weight. These bounds survive mixing over all permitted leaf assignments.

Take $\eta\le\epsilon/4$ for approximation or $\eta\le\delta/2$ for sampling. Install the computed tables on extra edges just above the leaves. After sampling the leaf assignments, sample each occupied subtree down to depth $H$ by the multinomial recursion, distributing labels uniformly given the child counts. Only $O(nH)$ occupied nodes are visited. Rounding rational choices within the remaining error budget gives the claimed bit bound.
\end{proof}

\section{An extension to log-concave flow weights}\label{sec:cycle}
Give vertex $v$ a prescribed number $s_v$ of labelled starts and $t_v$ of distinct terminal places, of equal totals over the graph. Edge $e$ has integer capacity $d_e$ and a nonnegative log-concave table $w_e(0),\ldots,w_e(d_e)$ with interval support, including its activity. Define
\begin{equation}\label{eq:flow}
 Z=\sum_f\prod_v F_v!\prod_e\frac{w_e(f_e)}{f_e!},\qquad
 F_v=s_v+\sum_{e\to v}f_e=t_v+\sum_{v\to e}f_e .
\end{equation}
Sum over integral flows $0\le f_e\le d_e$ satisfying the displayed balance at each vertex. Arrows indicate incoming and outgoing incidences. In an acyclic graph this is the path sum, since allocating the labelled arrivals and starts to outgoing edges and distinct terminals gives $F_v!/\prod_{v\to e}f_e!$ choices. Formula \eqref{eq:flow} defines the weight directly for graphs with cycles.

\begin{thm}\label{th:flow}
On any such graph each edge load has a log-concave distribution with interval support whenever $Z>0$. More precisely, if $C_k$ is the mass at $f_e=k$, then $C_k/w_e(k)$ on the positive table interval is log-concave. The partition function admits an exact representation as a specified coefficient of the product of two multiaffine log-concave polynomials on $2\sum_e d_e$ variables. For explicit rational tables and polynomially bounded totals and capacities this gives a fully polynomial randomized approximation scheme in the arithmetic model of Chen and Liu \cite[Theorem 1.6]{CL}.
\end{thm}
\begin{proof}
Use separate incidence variables $x_e$ at the head of each edge and $y_e$ at the tail. At $v$ set $Y_v=z_v+\sum_{v\to e}y_e$ and form
\begin{equation}\label{eq:vertex}
 t_v![z_v^{t_v}]\,Y_v^{s_v}\prod_{e\to v}(x_e+Y_v)^{d_e}.
\end{equation}
Multiply the coefficient of each outgoing $y_e^j$ by $w_e(j)$, extended by zero beyond its capacity. The initial polynomial is stable, hence Lorentzian, before the table operations. These operations preserve Lorentzianity or give zero. To see this first take a strictly positive log-concave table $w$. In each quadratic derivative where the variable was differentiated $j$ times, the Hessian changes by a common factor $w(j)$, diagonal congruence with entry $w(j+1)/w(j)$ in that coordinate, and subtraction of a nonnegative diagonal entry because $w(j+2)w(j)\le w(j+1)^2$. The support is unchanged, so the Hessian criterion \cite[Theorem 2.25]{BH} applies. Approximate interval-supported tables by positive ones with geometric tails of sufficiently small outward ratio and pass to the limit.

Polarize each incidence variable to $d_e$ copies. This preserves Lorentzianity \cite[Proposition 3.1]{BH}. Let $P$ be the product of the vertex polynomials obtained this way, and put
\[
 L=\prod_e\prod_{j=1}^{d_e}(x_{ej}+y_{ej}).
\]
The coefficient of the product of all variables in $PL$ is $Z$. To check it, a compatible term of $P$ chooses exactly one variable of each pair. At load $f_e$ it takes $f_e$ of the $y$ variables and the complementary $x$ variables. Before polarization \eqref{eq:vertex} contributes
\[
 F_v!\prod_{e\to v}\binom{d_e}{f_e}
       \prod_{v\to e}\frac{w_e(f_e)}{f_e!}.
\]
Polarization divides by the binomial coefficient on each incidence. Summing over the $\binom{d_e}{f_e}$ choices on the edge cancels the remaining denominator. This proves the identity.

To read one load, leave its pairs open. At every other pair apply $\partial_{x_{ij}}+\partial_{y_{ij}}$ and specialize that pair to zero in $P$. These are Lorentzian operations. Identify the remaining copies within each incidence. Conservation forces the exponents to sum to $d_e$, and the same cancellation leaves
\[
 \sum_{k=0}^{d_e}\binom{d_e}{k} C_k x^{d_e-k}y^k.
\]
The bivariate Lorentzian criterion is log-concavity of $C_k$ with interval support. Replacing the selected table by one everywhere gives the claim after dividing by $w_e(k)$.

Finally $P$ and $L$ are multiaffine and log-concave on the positive orthant. Their coefficient oracles use the displayed products and the incidence counts, since every variable of $P$ belongs to just one vertex. Flow feasibility with lower and upper bounds decides positivity and produces compatible initial sets for both oracles. The logarithms of the nonzero coefficient ranges are polynomially bounded by the table bit lengths and the factorials of the total size. All hypotheses of \cite[Theorem 1.6]{CL} are thus met. Their Corollary C.22 treats the product edge-weight model. Formula \eqref{eq:vertex} accounts for the additional local pairing multiplicities in \eqref{eq:flow}.
\end{proof}

\subsection*{Open question}
What is the sharp order, as $q\uparrow1$, of $\sup_{n\ge2}(N_{\min}(n,q)-n)$ in Theorem~\ref{th:complete}? The two bounds give orders $(1-q)^{-1}$ and $(1-q)^{-2}$.

\end{document}